\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Recovering a two-colouring from unreliable monochromatic triples},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}

\newcommand{\mc}{\operatorname{mc}}
\newcommand{\cG}{\mathcal G}
\newcommand{\cM}{\mathcal M}
\newcommand{\cC}{\mathcal C}

\begin{document}
\title[Two-colourings and unreliable triples]{Recovering a two-colouring from unreliable monochromatic triples}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 30, 2026}
\thanks{\textbf{AI disclosure.} AI systems developed the mathematical arguments and wrote the proofs and source under the contributor's supervision.
OpenAI Codex drafted an earlier note with Theorem \ref{thm:complete} and its application in Section \ref{sec:liu}.
Anthropic Claude developed the remaining results, wrote the manuscript, checked the literature and supplied the numerical tests and a partial Lean verification.
OpenAI Codex reviewed and revised the manuscript, including the comparison with Bollob\'as and Scott and the count for larger questions.
The proofs have not been independently refereed.}

\begin{abstract}
    The vertices of an $N$-element set are coloured with two colours, and a question asks whether three given vertices have the same colour.
    We study how many questions determine the colouring up to exchanging the colours when some answers are false.
    If all triples are asked, the answers to two inequivalent colourings differ in at least $\lfloor(N-2)^2/4\rfloor$ places for $N\ge5$, and this is sharp.
    Let $M(N,d)$ be the least number of triples whose answers differ in at least $d$ places for any two inequivalent colourings.
    We prove that $3M(N,d)/N=2d+\sqrt d+\Theta(d^{1/4})$ for large $d$ and $N\ge d^{3/2}$.
    For the lower bound we show how the links of different vertices constrain one another when most links nearly attain Edwards's bound for the maximum cut.
    With at most $e$ false answers, as $e\to\infty$ and $N\ge(2e+1)^{3/2}$, the minimum numbers of fixed and adaptive questions are asymptotic to $\frac43eN$ and $\frac13eN$, respectively.
\end{abstract}

\maketitle

\section{Introduction}

Let $V$ be a set of $N$ vertices and let $c:V\to\{0,1\}$ be an unknown colouring.
A \emph{question} is a triple $T\subset V$, and the correct answer tells us whether $T$ is monochromatic.
The answers do not distinguish $c$ from $1-c$, so we call $c$ and $c'$ \emph{equivalent} if $c'\in\{c,1-c\}$.
For $N\ge5$ the answers to all questions determine the equivalence class.
For $N=4$ they do not, because the three partitions into two pairs have no monochromatic triple.
We ask how many questions are needed if some of the answers are false.

Questions of this kind occur in several places.
In majority problems one asks whether $k$ balls have the same colour in order to find a ball of the larger colour class, and the algorithm of Gerbner and Vizer \cite{GeVi2019} also finds the classes.
For fixed questions without errors, the proof of \cite[Theorem 11]{GeVi2021} uses the obstruction that a vertex can be recoloured undetected if its link admits a two-colouring without monochromatic edges.
Here we require recovery of the entire partition and count how many answers change for every nontrivial set of recoloured vertices.
In community recovery the same answers appear under the name of homogeneity measurements \cite{AhLeSu2019}, there with random errors and random questions.
Exact recovery of partitions from pairs with a bounded number of adversarial errors is studied in \cite{DeMeTa2023}.
Our motivation was a measuring procedure proposed in \cite{Li2026}, see Section \ref{sec:liu}.

\subsection*{Fixed questions}

For $N\ge2$ and a set $H$ of triples in $V$ let $D(H)$ be the minimum, over all pairs of inequivalent colourings, of the number of $T\in H$ which are monochromatic for exactly one of them.
Error and erasure budgets $e,s$ are nonnegative integers.
As for every code, the answers to the questions in $H$ determine the equivalence class in spite of at most $e$ false and at most $s$ missing answers if and only if $D(H)>2e+s$.
We first compute $D$ for the set of all triples.

\begin{theorem}\label{thm:complete}
    If $H$ consists of all triples in a set of $N\ge5$ vertices, then
    $$
        D(H)=\Big\lfloor\frac{(N-2)^2}4\Big\rfloor.
    $$
\end{theorem}

For integers $N\ge2$ and $d\ge1$ let $M(N,d)$ be the least number of triples in a set $H$ on $N$ vertices with $D(H)\ge d$, with value $+\infty$ if no such set exists.
By Theorem \ref{thm:complete} such sets exist for $d\ge1$ if and only if $N\ge5$ and $N\ge2\sqrt d+2$.
Our main result determines $M(N,d)$ up to the third term.

\begin{theorem}\label{thm:main}
    There are absolute constants $c,C,d_0>0$ with the following properties for all integers $d\ge d_0$.
    \begin{enumerate}
        \item[(a)] For $N\ge2\sqrt d+3$ we have $M(N,d)\ge\frac N3\big(2d+\sqrt d+c\,d^{1/4}\big)$.
        \item[(b)] For $N\ge d^{3/2}$ we have $M(N,d)\le\frac N3\big(2d+\sqrt d+C\,d^{1/4}\big)$.
    \end{enumerate}
\end{theorem}

The restriction in (a) is natural.
If $d$ is a square with $d\ge4$ and $N=2\sqrt d+2$, then all $\binom N3=\frac N3(2d+\sqrt d)$ triples are needed and the term $d^{1/4}$ is absent.

We next relate the problem to maximum cuts.
Graphs are finite and simple unless we specify a multigraph.
For a graph $G$ let $e(G)$ be the number of edges, $\mc(G)$ the maximal number of edges in a cut, and $\beta(G)=e(G)-\mc(G)$ the minimal number of monochromatic edges in a two-colouring of the vertices.
Suppose that two colourings differ only at $v$.
Their answers to $\{v,y,z\}$ are different if and only if $y$ and $z$ have the same colour.
So $D(H)\ge d$ implies $\beta(L_v)\ge d$ for the \emph{link} $L_v$, which is the graph of all pairs $yz$ with $\{v,y,z\}\in H$.
Edwards \cite{Ed1973,Ed1975} proved that
\begin{equation}\label{eq:edwards}
    \mc(G)\ge\frac{e(G)}2+\frac{\sqrt{8e(G)+1}-1}8,
    \quad\text{equivalently}\quad
    e(G)\ge2\beta(G)+\sqrt{\beta(G)}.
\end{equation}
Summing over the vertices we get $3|H|\ge N(2d+\sqrt d)$.
Equality in \eqref{eq:edwards} holds for complete graphs of odd order.
If all links were complete graphs apart from isolated vertices, $H$ would be a disjoint union of complete systems.
With at least two components, flipping one of them would not be noticed.
The term $d^{1/4}$ is the price for connecting the pieces.
For the lower bound we need to know the graphs for which \eqref{eq:edwards} is nearly sharp.

\begin{theorem}\label{thm:stab}
    There are absolute constants $c_0,K,d_0>0$ such that the following holds.
    Let $d\ge d_0$, let $G$ be a graph with $\beta(G)\ge d$ and $e(G)=2d+\sqrt d+x$, where $0\le x\le c_0\sqrt d$.
    Then there is a set $C$ of vertices such that $\big||C|-1-2\sqrt d\,\big|\le Kx$, and $G$ differs from the complete graph on $C$ in at most $Kx^2$ edges.
\end{theorem}

The order $x^2$ is best possible.
For $K_{2s+1}\cup K_{2t+1}$ with $t\to\infty$ and $t=o(s)$ take $d=s^2+t^2$.
Then $x=s+t-\sqrt d\sim t$.
A clique missing at least $t$ vertices of either component omits at least $\binom t2$ edges.
Otherwise it adds at least $t^2$ edges between the components.

Alon \cite{Al1996} proved that the minimum maximum cut over graphs with $m$ edges is $\frac m2+\sqrt{m/8}+O(m^{1/4})$ and that the error is positive and of order $m^{1/4}$ for infinitely many $m$.
Theorem \ref{thm:stab} can also be deduced by adapting the proof of \cite[Theorem 1]{BoSc2002}, as we explain at the end of Section~3.
We give a different proof by random matchings.
The step specific to triples is in Section~4, where we use the consistency of the links to force an excess of order $d^{1/4}$ on average, even when individual links can attain equality.
Structural results for connected graphs with few edges above the bound $\frac12e+\frac14(n-1)$ are used in parameterized complexity \cite{CrJoMn2015}.

\subsection*{Adaptive questions}

Now each question may depend on the previous answers, and questions may be repeated.
Let $T(N,e)$ be the least number $q$ such that some strategy with at most $q$ questions determines the equivalence class for every colouring, provided that at most $e$ answers are false.

\begin{theorem}\label{thm:adaptive}
    Let $e\ge0$ and $N\ge2\sqrt{2e+1}+3$ be integers.
    \begin{enumerate}
        \item[(a)] For every $b\ge0$ we have
        $$
            T(N,e)\ge\frac{N-1+(e+1)bN}{\log_2(2^b+2^{3b})}.
        $$
        In particular $T(N,e)\ge N-1$ and $T(N,e)\ge\frac13(e+1)N$.
        \item[(b)] We have $T(N,e)\le(1+\frac e3)N+50(e+1)^2$.
    \end{enumerate}
\end{theorem}

For example, (a) with $b=0.75$ gives $T(N,2)\ge1.2N-1$, and with $b=1.1$ it gives $T(N,3)\ge1.5N-1$.
If every question is repeated until $e+1$ answers agree, as in \cite[Lemma 17]{DeMeTa2023}, one needs about $(e+1)N$ questions, so (b) saves two thirds of the additional cost.
For fixed $e$ the bounds in (a) and (b) differ by at most $\frac23N+O(1)$.
Let $e\to\infty$ with $N\ge(2e+1)^{3/2}$.
By Theorem \ref{thm:main} with $d=2e+1$, fixed questions need $\big(\frac43e+O(\sqrt e)\big)N$ triples.
Since $e^2=o(eN)$ in this range, $M(N,2e+1)/T(N,e)\to4$.

It is instructive to compare this with questions about pairs, where the correct answer tells whether two vertices have the same colour.
For fixed pairs the condition corresponding to $D(H)\ge d$ says that the graph of the questions is $d$-edge-connected, and by Harary's theorem \cite{Ha1962} the minimum is $\lceil dN/2\rceil$ for $2\le d<N$.
With $d=2e+1$ this is about $eN$, which is less than for triples.
For $e\ge1$ and $2e+1<N$ this also improves on the count $(2e+1)(N-1)$ asserted to be necessary for two nonempty classes in \cite[Lemma 10]{DeMeTa2023}.
For example, the nine edges of $K_{3,3}$ suffice for $N=6$ and $e=1$, since every nontrivial cut has size at least three, whereas that formula gives fifteen.
In the adaptive case the argument for $T(N,e)\ge\frac13(e+1)N$ gives $\frac12(e+1)N$ for pairs, and for large $e$ this is more than our upper bound for triples.
Thus, in the asymptotic range above, pairs cost less for fixed questions and triples cost less for adaptive ones.

\section{The distance of two colourings}

We write $c'=c+1_S$ if $c'$ arises from $c$ by changing the colours on $S\subset V$.
The colourings are inequivalent if and only if $S\ne\emptyset,V$.
A triple is \emph{split} by $S$ if it meets both $S$ and $V\setminus S$.
A split triple has exactly two vertices on one of the two sides, and we call them its \emph{pair}.
Let $G_S(H)$ be the multigraph on $V$ whose edges are the pairs of all $T\in H$ split by $S$.
We use $e$, $\mc$ and $\beta$ also for multigraphs, counting multiplicities.

\begin{lemma}\label{lem:beta}
    For every set $H$ of triples in $V$ the number $D(H)$ is the minimum of $\beta(G_S(H))$ over all $S\subset V$ with $S\ne\emptyset,V$.
\end{lemma}

\begin{proof}
    Let $c'=c+1_S$.
    If $T$ is not split, it is monochromatic for both colourings or for none.
    Let $T$ be split with the pair $\{y,z\}$ and the third vertex $x$.
    If $c(y)\ne c(z)$, then $T$ is not monochromatic for either colouring.
    If $c(y)=c(z)$, then $T$ is monochromatic for exactly one of them, because the difference $c(x)-c(y)$ changes.
    So the number of $T\in H$ which distinguish $c$ and $c'$ is the number of edges of $G_S(H)$ which are monochromatic for $c$.
    The minimum over $c$ is $\beta(G_S(H))$.
\end{proof}

Clearly $\beta(G)\ge\sum_i\beta(G_i)$ if the edges of $G$ are partitioned into graphs $G_i$.
For the complete graph $K_n$ we have
\begin{equation}\label{eq:f}
    \beta(K_n)=f(n),\qquad f(n)=\binom n2-\Big\lfloor\frac{n^2}4\Big\rfloor=\Big\lfloor\frac{(n-1)^2}4\Big\rfloor\ge\frac{n(n-2)}4.
\end{equation}

\begin{lemma}\label{lem:F}
    Let $H$ be the set of all triples in a set of $n\ge5$ vertices and let $|S|=k$ with $1\le k\le n-1$.
    Then $\beta(G_S(H))=F(n,k)$, where
    $$
        F(n,k)=(n-k)f(k)+kf(n-k)\ge\Big\lfloor\frac{(n-2)^2}4\Big\rfloor.
    $$
    There is equality for $k=1$, and $F(n,k)\ge\frac12(n-2)(n-4)$ if $2\le k\le n-2$.
\end{lemma}

\begin{proof}
    In $G_S(H)$ every pair in $S$ has multiplicity $n-k$, every pair in the complement has multiplicity $k$, and there are no other edges.
    This gives the formula for $\beta(G_S(H))$, and $F(n,1)=f(n-1)$.
    For $2\le k\le n-2$ we use \eqref{eq:f} and obtain
    $$
        \begin{aligned}
            F(n,k)&\ge\frac{k(n-k)}4\big((k-2)+(n-k-2)\big)\\
            &=\frac{k(n-k)(n-4)}4\ge\frac{(n-2)(n-4)}2.
        \end{aligned}
    $$
    For $n\ge6$ the last number is at least $\frac14(n-2)^2$.
    For $n=5$ we have $F(5,2)=F(5,3)=2f(3)=2=\lfloor\frac94\rfloor$.
\end{proof}

Theorem \ref{thm:complete} follows from Lemmas \ref{lem:beta} and \ref{lem:F}.

\begin{proof}[Proof of Theorem \ref{thm:main}{\rm(b)}]
    Let $s,\sigma\ge2$ be integers with
    \begin{equation}\label{eq:param}
        s^2+\sigma^2\ge d,\qquad(2s+2)\sigma^2\ge d,\qquad2s(s-1)\ge d.
    \end{equation}
    Put $h=2s+2$ and $g=2\sigma+2$, and let $H_0$ be the set of all triples contained in a row or in a column of an array with $g$ rows of $h$ vertices.
    It has $N_0=gh$ vertices, and each vertex lies in
    \begin{equation}\label{eq:m0}
        m_0=\binom{h-1}2+\binom{g-1}2=2s^2+s+2\sigma^2+\sigma
    \end{equation}
    triples, so $|H_0|=\frac13N_0m_0$.

    \emph{We claim that $D(H_0)\ge d$.}
    Let $\emptyset\ne S\subsetneq V$.
    The pairs of split triples of different rows and columns are different, so $\beta(G_S(H_0))$ is at least the sum of the corresponding numbers for single rows and columns.
    By Lemma \ref{lem:F} a row which is split by $S$ contributes at least $s^2$, and it contributes at least $2s(s-1)$ if each side contains at least two vertices of the row.
    A split column contributes at least $\sigma^2$.
    If no row is split, then all $2s+2$ columns are split, and we are done by the second condition in \eqref{eq:param}.
    If two rows are split, their contribution is at least $2s^2\ge d$.
    Suppose that exactly one row $R$ is split.
    By the third condition we may assume that $S$ or its complement meets $R$ in one vertex $v$, and by symmetry that $S\cap R=\{v\}$.
    If another row is contained in $S$, then all columns not containing $v$ are split.
    Otherwise $S=\{v\}$, and the column of $v$ is split.
    So the sum is at least $s^2+\sigma^2\ge d$.

    \emph{Choice of parameters.}
    Let $s=\lceil\sqrt d\,\rceil-2$ and $\sigma=\lceil\sqrt{d-s^2}\,\rceil$.
    Then $\sqrt d\le d-s^2\le4\sqrt d$ and $\sqrt d\le\sigma^2\le d-s^2+4d^{1/4}+1$.
    Hence \eqref{eq:param} holds for large $d$, and
    $$
        m_0=2(s^2+\sigma^2)+s+\sigma\le2d+\sqrt d+10d^{1/4}+2,\qquad4d^{3/4}\le N_0\le16d^{3/4}.
    $$

    \emph{Many vertices.}
    If two sets of triples with $D\ge d$ have one common vertex, then their union also has this property, because a nontrivial $S$ splits the vertex set of one of them.
    If $D(H)\ge d$, we can also add a new vertex $v$ and all triples $\{v,y,z\}$ with $y,z$ in a fixed set of $q$ old vertices such that $f(q)\ge d$.
    Indeed, either $S$ splits the old vertex set or $\{v\}$ is one of the two sides.
    Here we take $q=\lceil2\sqrt d\,\rceil+1$, which requires at most $6d$ triples.
    Given $N\ge d^{3/2}$ we glue $\lfloor(N-1)/(N_0-1)\rfloor$ copies of $H_0$ along one vertex and add fewer than $N_0$ single vertices.
    The number of triples is at most
    $$
        \frac N{N_0-1}\cdot\frac{N_0m_0}3+6dN_0\le\frac N3\Big(m_0+\frac{m_0}{N_0-1}\Big)+96d^{7/4}.
    $$
    Since $m_0\le4d$ and $d^{7/4}\le Nd^{1/4}$, this gives (b).
\end{proof}

\section{Graphs with nearly minimal maximum cut}

We write $s(G)=\mc(G)-\frac12e(G)$, so that $e(G)=2\beta(G)+2s(G)$.
Edwards \cite{Ed1973,Ed1975} also proved that
\begin{equation}\label{eq:conn}
    s(G)\ge\tfrac14(n-1)\qquad\text{for connected graphs with $n$ vertices.}
\end{equation}
We have $s(G)=\sum s(G_i)$ for the components $G_i$, since we may maximize their cuts separately.
The next lemma improves \eqref{eq:conn} for graphs which are close to a complete graph but not equal to it.

\begin{lemma}\label{lem:var}
    Let $C$ be a set of $n\ge12$ vertices of a graph $G$.
    Let $F$ be the set of pairs in $C$ which are not edges of $G$, and let $O$ be the set of edges of $G$ which are not contained in $C$.
    Suppose that every vertex of $C$ lies in at most $n/3$ pairs from $F$, and that every vertex outside $C$ has at most $4n/5$ neighbours in $C$.
    Then
    $$
        s(G)\ge\frac{n-1}4-\frac{|F|}{2(n-1)}+\frac1{260}\sqrt{|F|+|O|}.
    $$
\end{lemma}

\begin{proof}
    If $|F|+|O|=0$, a balanced cut of the clique gives the claimed inequality.
    Assume henceforth that $|F|+|O|>0$.
    Let $\pi$ be a uniformly random matching in $C$ which covers all vertices of $C$, or all but one if $n$ is odd.
    Given $\pi$, choose independent random signs for the pairs of $\pi$ and for the vertices not covered by $\pi$.
    The two vertices of a pair $\{a,a'\}\in\pi$ with the sign $\varepsilon$ get the signs $\varepsilon$ and $-\varepsilon$ in an order fixed in advance.
    The signs of the vertices define a cut.
    All edges in $\pi$ are cut, so the number of cut edges minus $\frac12e(G)$ is equal to $\frac12|\pi\setminus F|-\frac12Q$, where $Q$ is a quadratic form in the independent signs without diagonal terms.

    Let $\Sigma=\E(Q^2\mid\pi)$.
    This is the sum of the squares of the coefficients of $Q$.
    By the Bonami lemma \cite[Section 9.1]{OD2014} we have $\E(Q^4\mid\pi)\le81\Sigma^2$, so H\"older's inequality gives $\E(|Q|\mid\pi)\ge\frac19\sqrt\Sigma$.
    Since $Q$ has mean zero, some choice of the signs gives $-Q\ge\frac1{18}\sqrt\Sigma$.
    Hence for every $\pi$
    \begin{equation}\label{eq:pi}
        s(G)\ge\frac{n-1}4-\frac{|\pi\cap F|}2+\frac1{36}\sqrt\Sigma.
    \end{equation}
    We average over $\pi$.
    A given pair in $C$ belongs to $\pi$ with probability at most $1/(n-1)$, which gives the second term of the assertion.

    Let $\varphi$ be the indicator of $F$.
    For two pairs $\{a,a'\},\{b,b'\}\in\pi$ the coefficient of $Q$ is up to the sign
    $$
        w=\varphi(ab)+\varphi(a'b')-\varphi(ab')-\varphi(a'b).
    $$
    If $z$ is a single vertex outside $C$, the coefficient for $z$ and $\{a,a'\}$ is $\pm(1_{za\in O}-1_{za'\in O})$, and each edge in $O$ outside $C$ gives a coefficient $1$.
    If $n$ is odd, the coefficient for the uncovered vertex of $C$ and a matched pair is again a signed difference of two missing-edge indicators, and each incident edge to the outside contributes a single coefficient of absolute value one.
    In all cases the square of a coefficient is at most twice the number of elements of $F\cup O$ which occur in it, so
    \begin{equation}\label{eq:sigma}
        \Sigma\le2(|F|+|O|).
    \end{equation}
    Next we bound $\E\Sigma$ from below.
    Randomly ordering and orienting the matched pairs leaves $\Sigma$ unchanged and makes the four vertices in $w$ a uniform ordered quadruple of distinct elements of $C$.
    With $p=\E\varphi(ab)=2|F|/(n(n-1))$ we have
    $$
        \E w^2\ge4p-8\,\E\varphi(ab)\varphi(ab')\ge4p\Big(1-\frac{2(n/3-1)}{n-2}\Big)\ge\frac43p,
    $$
    because $ab\in F$ is contained in at most $n/3-1$ further pairs $ab'\in F$.
    There are at least $\frac18(n-1)(n-3)$ choices of two pairs of $\pi$, so their contribution to $\E\Sigma$ is at least $|F|(n-3)/(3n)\ge\frac14|F|$.
    If $z\notin C$ has $A$ neighbours in $C$, then its contribution is at least
    $$
        \frac{n-1}2\cdot\frac{2A(n-A)}{n(n-1)}\ge\frac A5.
    $$
    Altogether $\E\Sigma\ge\frac15(|F|+|O|)$.
    By \eqref{eq:sigma} we get
    $$
        \E\sqrt\Sigma\ge\frac{\E\Sigma}{\sqrt{2(|F|+|O|)}}\ge\frac{\sqrt{|F|+|O|}}{5\sqrt2},
    $$
    and $36\cdot5\sqrt2<260$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:stab}]
    Put $r=\sqrt d$ and $c_0=\frac1{300}$.
    We may assume that $G$ has no isolated vertices.
    Since $\beta(G)\ge d$, we have $s(G)\le\frac12(r+x)$.
    Let $n_1\ge n_2\ge\dots$ be the numbers of vertices of the components.
    By \eqref{eq:conn}
    \begin{equation}\label{eq:T}
        \sum_i(n_i-1)\le2r+2x.
    \end{equation}
    Hence $2r^2+r+x=e(G)\le\sum_i\frac12n_i(n_i-1)\le n_1(r+x)$, and
    $$
        n_1\ge\frac{2r^2+r+x}{r+x}=2r+1-\frac{2rx}{r+x}\ge2r+1-2x.
    $$
    By \eqref{eq:T} also $n_1\le2r+1+2x$, and the remaining components satisfy $\sum_{i\ge2}(n_i-1)\le4x$.
    So they have at most $8x^2+2x$ edges.
    Let $V_1$ be the vertex set of the largest component.
    The number of pairs in $V_1$ which are not edges is at most
    $$
        \tfrac12(2r+1+2x)(2r+2x)-(2r^2+r+x)+8x^2+2x=4rx+10x^2+2x\le6rx
    $$
    for large $r$.
    Let $Z$ be the set of $v\in V_1$ which are not adjacent to at least $n_1/4$ other vertices of $V_1$.
    Then $|Z|\le48rx/n_1\le27x$.
    Put $C=V_1\setminus Z$ and $n=|C|$.
    Then $2r-29x\le n-1\le2r+2x$, and in particular $n\ge\frac34n_1$ and $n\ge12$ for large $r$.

    We apply Lemma \ref{lem:var}.
    A vertex of $C$ lies in fewer than $n_1/4\le n/3$ pairs from $F$.
    A vertex of $Z$ is nonadjacent to at least $n_1/4-27x\ge n_1/5\ge n/5$ vertices of $C$, since $27x\le n_1/20$ by the choice of $c_0$.
    The vertices outside $V_1$ have no neighbours in $C$.
    Therefore
    $$
        \frac{\sqrt{|F|+|O|}}{260}\le\frac{r+x}2-\frac{n-1}4+\frac{|F|}{2(n-1)}\le\frac x2+\frac{29x}4+2x\le10x,
    $$
    where we used $|F|\le6rx$ and $n-1\ge\frac32r$.
    Thus $|F|+|O|\le(2600x)^2$, and this is the number of edges in which $G$ and the complete graph on $C$ differ.
\end{proof}

\begin{remark}\label{rem:scott}
    Here is the alternative argument from the proof of \cite[Theorem 1, pp.~14--17 of the author's copy]{BoSc2002}, adapted to our parameters.
    Retain the notation above and let $v$ be the number of nonisolated vertices.
    Since $n_i\ge2$, \eqref{eq:T} and $n_1\ge2r+1-2x$ give
    $$
        v\le n_1+2\sum_{i\ge2}(n_i-1)\le2r+1+6x.
    $$
    Write $\chi$ for the chromatic number.
    A random balanced split of the $\chi$ colour classes cuts each edge with probability at least $1/2+1/(2\chi)$.
    Hence $\chi\ge e(G)/(r+x)\ge2r+1-2x$.
    A maximum matching of size $a$ in the complement on these $v$ vertices gives a colouring with $v-a$ colours by pairing its endpoints.
    Its unmatched vertices form a clique $X$ of size $t=v-2a\ge2\chi-v\ge2r+1-10x$.

    At most $16x$ vertices remain.
    If one has $A$ neighbours in $X$, put as many of them as possible in the larger half of a balanced split of $X$ and put the vertex in the other half.
    Placing the remaining vertices independently at random gives
    $$
        \frac{r+x}2\ge s(G)\ge\frac{t-1}4+\frac12\min(A,t-A).
    $$
    Thus $\min(A,t-A)\le6x$.
    Adjoin to $X$ those vertices with $A>t/2$.
    The resulting clique requires at most $16x\cdot6x+\binom{v-t}2\le224x^2$ edge changes, and its order lies between $t$ and $v$.
\end{remark}

\section{The lower bound for fixed questions}

In this section we prove Theorem \ref{thm:main}(a).
Let $H$ be a set of triples on $V$ with $|V|=N\ge2\sqrt d+3$ and $D(H)\ge d$, and put $r=\sqrt d$.
For $v\in V$ let $m_v=e(L_v)$.
By Lemma \ref{lem:beta} with $S=\{v\}$ and \eqref{eq:edwards} we have $\beta(L_v)\ge d$ and
$$
    m_v=2d+r+x_v,\qquad x_v\ge0.
$$
Let $K$ be the constant from Theorem \ref{thm:stab}.
We fix
$$
    \eta=\tfrac1{100},\qquad c_2=\sqrt{\eta/K},\qquad c_1=\frac{\eta c_2}{60}
$$
and assume, to get a contradiction for large $d$, that
\begin{equation}\label{eq:contra}
    \sum_{v\in V}x_v\le c_1r^{1/2}N.
\end{equation}
This proves the theorem with $c=c_1$, since $3|H|=\sum_vm_v$.
All inequalities below are claimed for $d\ge d_0$ with an absolute constant $d_0$.

A vertex $v$ is \emph{good} if $x_v\le c_2r^{1/2}$.
Let $\cG$ be the set of good vertices.
By \eqref{eq:contra} we have $|\cG|\ge(1-c_1/c_2)N\ge\frac12N$.
Theorem \ref{thm:stab} applies to the links of good vertices.
For $v\in\cG$ we obtain a set $C_v\subset V\setminus\{v\}$ such that $L_v$ differs from the complete graph on $C_v$ in a set $R_v$ of pairs with $|R_v|\le\eta r$.
We put $B_v=C_v\cup\{v\}$ and write $\deg_R(u)$ for the number of pairs in $R$ which contain $u$.

\begin{lemma}\label{lem:good}
    \begin{enumerate}
        \item[(i)] There is one integer $n$ with $|C_v|=n$ for all $v\in\cG$.
        It satisfies $|n-1-2r|\le\frac1{16}$ and $\big|\binom n2-(2d+r)\big|\le2\eta r$.
        \item[(ii)] If $u,v\in\cG$ and $u\in C_v$, then $v\in C_u$ and
        $$
            |B_v\setminus B_u|=|B_u\setminus B_v|\le\deg_{R_v}(u)+\deg_{R_u}(v).
        $$
    \end{enumerate}
\end{lemma}

\begin{proof}
    Let $v\in\cG$ and $|C_v|-1=2r+t$.
    Then $m_v$ differs from $\binom{|C_v|}2=2r^2+r+\frac12t(4r+1+t)$ by at most $\eta r$, and $x_v\le\eta r$ for large $d$.
    So $|t|(4r+1+t)\le4\eta r$, which implies $|t|\le\frac1{16}$.
    There is at most one integer within $\frac1{16}$ of $2r+1$, and (i) follows.

    For (ii) note that the degree of $u$ in $L_v$ and the degree of $v$ in $L_u$ are both equal to the number of triples in $H$ containing $u$ and $v$.
    Since $u\in C_v$, this number is at least $n-1-\eta r\ge r$.
    If $v\notin C_u$, then all these triples would give pairs in $R_u$, which has fewer elements.
    So $v\in C_u$.
    Let $w\in B_u\setminus B_v$.
    Then $w\in C_u$ and $w\ne u,v$.
    If $\{u,v,w\}\in H$, then $uw$ is an edge of $L_v$ with $w\notin C_v$, and thus $uw\in R_v$.
    Otherwise $vw$ is a pair in $C_u$ which is not an edge of $L_u$, and thus $vw\in R_u$.
    Finally $|B_u|=|B_v|$ by (i).
\end{proof}

\begin{lemma}\label{lem:choice}
    There is $v\in\cG$ such that
    $$
        \sum_{u\in\cG\cap C_v}\deg_{R_u}(v)\le6\eta r\qquad\text{and}\qquad\sum_{u\in C_v}x_u\le60c_1r^{3/2}.
    $$
\end{lemma}

\begin{proof}
    For $v\in\cG$ denote the first sum by $P(v)$ and let $X(v)=\sum_{u\in C_v}x_u/m_u$.
    We have
    $$
        \sum_{v\in\cG}P(v)\le\sum_{u\in\cG}\sum_{v\in V}\deg_{R_u}(v)=\sum_{u\in\cG}2|R_u|\le2\eta r|\cG|.
    $$
    If $u\in C_v$ with $v\in\cG$, then $v$ has degree at least $r$ in $L_u$, as in the proof of Lemma \ref{lem:good}.
    So for a given $u\in V$ there are at most $2m_u/r$ such $v$, and \eqref{eq:contra} gives
    $$
        \sum_{v\in\cG}X(v)\le\sum_{u\in V}\frac{2m_u}r\cdot\frac{x_u}{m_u}\le2c_1r^{-1/2}N\le4c_1r^{-1/2}|\cG|.
    $$
    By Markov's inequality there is $v\in\cG$ with $P(v)\le6\eta r$ and $X(v)\le12c_1r^{-1/2}\le\frac12$.
    For $u\in C_v$ it follows that $x_u\le\frac12m_u$, hence $m_u\le2(2d+r)\le5d$ and $x_u\le5d\cdot x_u/m_u$.
    Summing we get $\sum_{u\in C_v}x_u\le5dX(v)\le60c_1r^{3/2}$.
\end{proof}

We fix $v$ from Lemma \ref{lem:choice} and put $B=B_v$.
Then $|B|=n+1<2r+3\le N$, so $B\ne V$.
For $u\in B$ let $f_u$ be the number of pairs in $B\setminus\{u\}$ which are not edges of $L_u$, and let $o_u$ be the number of edges of $L_u$ which are not contained in $B\setminus\{u\}$.
Then
\begin{equation}\label{eq:count}
    m_u=\binom n2-f_u+o_u\qquad(u\in B).
\end{equation}

\begin{lemma}\label{lem:lowf}
    We have $\sum_{u\in B}f_u\ge2d-6\eta d$.
\end{lemma}

\begin{proof}
    By Lemma \ref{lem:beta} at least $e(G_B(H))\ge2\beta(G_B(H))\ge2d$ triples in $H$ are split by $B$.
    Each of them contains some $u\in B$ and a vertex outside $B$, so it is counted in $o_u$, and $\sum_{u\in B}o_u\ge2d$.
    By \eqref{eq:count} and Lemma \ref{lem:good}(i) we have $o_u\le f_u+x_u+2\eta r$.
    Since $n+1\le\frac52r$, the sum of the terms $2\eta r$ is at most $5\eta d$.
    The sum of all $x_u$ is at most $60c_1r^{3/2}+c_2r^{1/2}\le\eta d$.
\end{proof}

So many triples in $B$ do not belong to $H$.
Let $\cM$ be the set of these triples.
Then $f_u$ is the number of elements of $\cM$ which contain $u$.
We show that $\cM$ is small, first for triples with a good vertex.

\begin{lemma}\label{lem:goodf}
    We have $\sum_{u\in\cG\cap B}f_u\le24\eta d$.
\end{lemma}

\begin{proof}
    We have $f_v\le|R_v|\le\eta r$.
    Let $u\in\cG\cap C_v$.
    A pair in $B\setminus\{u\}$ which is not an edge of $L_u$ belongs to $R_u$ or contains a vertex of $B\setminus B_u$.
    By Lemma \ref{lem:good}(ii) we get
    $$
        f_u\le\eta r+n\big(\deg_{R_v}(u)+\deg_{R_u}(v)\big).
    $$
    Summing over $u\in\cG\cap C_v$ and using Lemma \ref{lem:choice} we get at most $n\eta r+n(2\eta r+6\eta r)=9\eta nr\le\frac{45}2\eta d$.
    Adding $f_v\le\eta r$ gives the assertion.
\end{proof}

Let $Y=B\setminus\cG$.
Every $u\in Y$ belongs to $C_v$ and satisfies $x_u>c_2r^{1/2}$, so Lemma \ref{lem:choice} yields
\begin{equation}\label{eq:Y}
    |Y|\le60(c_1/c_2)r=\eta r.
\end{equation}
For $u\in Y$ let $f_u'$ be the number of triples in $\cM$ which contain $u$ and a good vertex, and let $f_u''=f_u-f_u'$ be the number of those contained in $Y$.
A triple is counted in at most two of the numbers $f_u'$, and therefore
\begin{equation}\label{eq:fprime}
    \sum_{u\in Y}f_u'\le48\eta d
\end{equation}
by Lemma \ref{lem:goodf}.

\begin{lemma}\label{lem:bad}
    For $u\in Y$ we have $f_u''\le x_u+\frac13f_u'+\frac1{16}$.
\end{lemma}

\begin{proof}
    Let $A=B\setminus\{u\}$, so $|A|=n$.
    Choose at random a set $S\subset A$ with $\lfloor n/2\rfloor$ elements which contains $Y\setminus\{u\}$, and place all other vertices of $L_u$ outside $A$ independently on one of the two sides.
    This is possible by \eqref{eq:Y}.
    The complete graph on $A$ has $\lfloor n^2/4\rfloor$ cut edges.
    A pair in $Y\setminus\{u\}$ is never cut.
    Put $y=|Y|-1$ and $b=\lfloor n/2\rfloor$.
    A pair with one prescribed endpoint is cut with probability $(n-b)/(n-y)$.
    For two free endpoints this probability is $2(b-y)(n-b)/((n-y)(n-y-1))$.
    Both are at most $2/3$ for large $d$, since $y\le\eta r$ and $n=2r+O(1)$.
    An edge of $L_u$ which is not contained in $A$ is cut with probability $\frac12$.
    Taking expectations we get
    $$
        \mc(L_u)\ge\Big\lfloor\frac{n^2}4\Big\rfloor-\frac23f_u'+\frac12o_u.
    $$
    We insert this and \eqref{eq:count} into $2d\le2\beta(L_u)=2m_u-2\mc(L_u)$ and eliminate $o_u$.
    The result is
    $$
        2d\le m_u+\binom n2-2\Big\lfloor\frac{n^2}4\Big\rfloor-f_u''+\frac13f_u'.
    $$
    Here $\binom n2-2\lfloor n^2/4\rfloor\le-\frac12(n-1)\le-r+\frac1{32}$ by Lemma \ref{lem:good}(i), and $m_u=2d+r+x_u$.
\end{proof}

\begin{proof}[End of the proof of Theorem \ref{thm:main}{\rm(a)}]
    By Lemmas \ref{lem:bad} and \ref{lem:choice} and by \eqref{eq:Y} and \eqref{eq:fprime}
    $$
        \sum_{u\in Y}f_u''\le60c_1r^{3/2}+16\eta d+\eta r\le18\eta d.
    $$
    Together with \eqref{eq:fprime} and Lemma \ref{lem:goodf} we get
    $$
        \sum_{u\in B}f_u\le24\eta d+48\eta d+18\eta d=90\eta d<d.
    $$
    This contradicts Lemma \ref{lem:lowf}, because $2d-6\eta d>d$.
\end{proof}

\begin{remark}
    For fixed $d\ge1$ the limit $\mu(d)=\lim_{N\to\infty}M(N,d)/N$ exists and equals $\inf_{N\ge2}M(N,d)/(N-1)$.
    Indeed, fix $h$ with $M(h,d)<\infty$ and write $N-1=q(h-1)+r$ with $0\le r<h-1$.
    For $q\ge1$ glue $q$ copies of an optimal system along one common vertex and add $r$ vertices as in the proof of Theorem \ref{thm:main}(b).
    This gives $M(N,d)\le qM(h,d)+O_{h,d}(1)$, so the upper limit is at most $M(h,d)/(h-1)$.
    The lower limit is at least the stated infimum since $(N-1)/N\to1$.
    So $3\mu(d)=2d+\sqrt d+\Theta(d^{1/4})$.
\end{remark}

\section{Adaptive questions}

\begin{proof}[Proof of Theorem \ref{thm:adaptive}{\rm(a)}]
    Consider a strategy with at most $q$ questions.
    We describe an adversary who gives only true answers for some colouring, which is not fixed in advance.
    Let $\cC$ be the set of equivalence classes which agree with all previous answers.
    At the beginning $|\cC|=2^{N-1}$.
    Put
    $$
        a=\log_2(2^b+2^{3b}),\qquad p_1=2^{3b-a},\qquad p_0=2^{b-a},
    $$
    so that $p_1+p_0=1$.
    Suppose that the next triple is monochromatic for a fraction $p$ of the elements of $\cC$.
    The adversary answers that it is monochromatic if $p\ge p_1$, and that it is not if $p<p_1$.
    In the second case $1-p>p_0$.
    So $\cC$ never becomes empty.

    At the end let $c$ be a colouring with class in $\cC$.
    Another class would agree with the answers up to as many false ones as there were questions distinguishing it from $c$.
    Since the strategy tolerates $e$ false answers, there are at least $e+1$ such questions for every other class.
    First, this implies $|\cC|=1$.
    Second, for each vertex $x$ at least $e+1$ questions distinguish $c$ from the colouring which differs from $c$ only at $x$.
    If a triple is monochromatic for $c$, it does this for its three vertices.
    Otherwise it does this for one vertex.

    For each question consider the number $\log_2(|\cC|/|\cC'|)+b\ell$, where $\cC'$ is the next set and $\ell\in\{3,1\}$ is the number of vertices just described.
    It is at most $-\log_2p_1+3b=a$ in the first case and at most $-\log_2p_0+b=a$ in the second one.
    The sum over all questions is at least $N-1+b(e+1)N$.
    Hence $qa\ge N-1+(e+1)bN$.
    For $b=0$ this is $q\ge N-1$, and for $b\to\infty$ we get $q\ge\frac13(e+1)N$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:adaptive}{\rm(b)}]
    Let $h=\max\{5,\lceil2\sqrt{2e+1}\,\rceil+2\}$ and fix a set $A$ of $h$ vertices.
    We have $h\le N$ and $\lfloor\frac14(h-2)^2\rfloor\ge2e+1$.
    By Theorem \ref{thm:complete} all $\binom h3$ questions in $A$ determine the colours in $A$ up to equivalence.
    We choose one of the two colourings and two vertices $a,a'\in A$ of the same colour.
    For $x\notin A$ the correct answer to $\{x,a,a'\}$ gives the colour of $x$.

    \emph{First stage.}
    We ask $\{x,a,a'\}$ once for every $x\notin A$.
    The answer defines the \emph{assumed} colour of $x$.
    Let $U$ be the set of vertices whose colour has not been confirmed yet.
    At the beginning $U=V\setminus A$.

    \emph{Second stage.}
    It consists of $e$ rounds.
    In each round we choose disjoint triples in $U$ such that the assumed colours in each triple are equal and no pair of vertices has occurred together in a triple of an earlier round.
    A greedy choice is possible until fewer than $4e+3$ vertices of each colour are left.
    Indeed, after choosing $x$ we have to avoid at most $2(e-1)$ vertices for the second one and at most $4(e-1)$ for the third one.
    We ask these triples, and we ask $\{x,a,a'\}$ for the remaining vertices $x\in U$.
    There is a \emph{conflict} if an answer contradicts the assumed colours.
    Then for each vertex $x\in U$ in the question we ask $\{x,a,a'\}$ another $2e+1$ times and take the majority.
    This is the correct colour, and we remove $x$ from $U$.

    \emph{Number of questions.}
    In a conflict the answer itself is false or some vertex in the question has a wrong assumed colour, which came from a false answer in the first stage.
    Such a vertex is removed from $U$.
    So we can assign to different conflicts different false answers, and there are at most $e$ conflicts.
    Hence we ask at most
    $$
        \binom h3+(N-h)+e\Big(\frac N3+2(4e+2)\Big)+3e(2e+1)\le\Big(1+\frac e3\Big)N+\binom h3+14e^2+7e
    $$
    questions.
    From $h\le2\sqrt{2e+1}+3\le6\sqrt{e+1}$ we get $\binom h3\le36(e+1)^2$, and the bound in (b) follows.

    \emph{Correctness.}
    Suppose that at the end some $x\in U$ has a wrong assumed colour.
    Let $W$ be the set of all vertices whose colour was wrongly assumed in the first stage, and let $k=|W|\ge1$.
    There were $k$ false answers in the first stage.
    In every round $x$ occurred in one question without a conflict.
    The answer was false unless this question was a triple contained in $W$.
    The triples of different rounds which contain $x$ have no other common vertex, so the exception happens in at most $\frac12(k-1)$ rounds.
    Thus there were at least $k+e-\frac12(k-1)>e$ false answers, a contradiction.
\end{proof}

\begin{remark}
    Without errors we have $N\le T(N,0)\le N+3$ for $N\ge6$.
    For the lower bound note that a triple is monochromatic for a quarter of all classes, so after a negative answer more than $2^{N-2}$ classes remain.
    For the upper bound, an exhaustive search gives $T(5,0)=T(6,0)=9$.
    With six vertices determined we have a pair of the same colour and can use one question per additional vertex.
    The accompanying program tests whether a set of possible classes can be distinguished in $j$ questions by trying every triple and recursing on both answer sets with budget $j-1$.
    It accepts singletons and rejects sets of size greater than $2^j$.
\end{remark}

\section{An example and questions}\label{sec:liu}

Liu \cite[Section 2.4]{Li2026} considers five events with signs $B_1,\dots,B_5\in\{0,1\}$ of projections of one random Gaussian vector.
For a triple of events two readings are combined into a number which is $0$ if the three signs are equal and $1$ otherwise, and by \cite[Proposition 3]{Li2026} the ten triples determine the signs up to a common change.
Theorem \ref{thm:complete} gives the tolerance for errors of this procedure, with $N$ events instead of five.
Five events detect one false reading of a triple but do not always allow us to correct it.
Six events correct one false reading even if another one is missing, since $D=4$.
For many events and one false reading Theorem \ref{thm:adaptive}(b) shows that about $\frac43N$ triples are enough if they can be chosen adaptively, instead of all $\binom N3$.
This concerns only the combinatorial part of the procedure.
All triples have to refer to the same signs, and a sign which is false before the readings cannot be detected in this way.
We do not discuss the physical interpretation proposed in \cite{Li2026}.

\begin{question}
    What is the limit of $T(N,1)/N$?
    By Theorem \ref{thm:adaptive} it lies between $1$ and $\frac43$, if it exists.
\end{question}

The adversary in the proof of Theorem \ref{thm:adaptive}(a) cannot give more for $e=1$, because $1+2b\le\log_2(2^b+2^{3b})$ for $b\ge0$.
So it is conceivable that one false answer costs only $o(N)$ additional questions.

\begin{question}
    Let $k\ge4$ and ask whether $k$ given vertices have the same colour.
    What is the least number of fixed questions with distance at least $d$?
\end{question}

For a split $k$-set $T$ the answer changes exactly when both $T\cap S$ and $T\setminus S$ are monochromatic, possibly in different colours.
For a single changed vertex only its $(k-1)$-uniform link matters.
Each link edge is monochromatic with probability $2^{2-k}$ in a uniform random colouring, so the degree at every vertex is at least $2^{k-2}d$ and at least $2^{k-2}dN/k$ questions are needed.
We do not know the next term.

For the complete system let $B(j,a)=\binom{\lfloor j/2\rfloor}{a}+\binom{\lceil j/2\rceil}{a}$.
Balancing the colours on each side minimizes the number of monochromatic $a$-sets there simultaneously for every $a\ge1$, by convexity of the binomial coefficients in the upper argument.
Thus for $|S|=s$ the minimum number of changed answers is
$$
    \sum_{a=1}^{k-1} B(s,a)B(N-s,k-a).
$$
For $k=4$ and $N=8$ the values for $s=1,2,3,4$ are $5,4,7,4$, respectively.
Hence changing a single vertex need not attain the distance.

The Lean file in the source archive verifies the case distinction in the proof of Lemma \ref{lem:beta}, the bound for $F(n,k)$ in Lemma \ref{lem:F}, the elimination at the end of the proof of Lemma \ref{lem:bad}, and the bound for the gain of one question in the proof of Theorem \ref{thm:adaptive}(a).
Theorem \ref{thm:stab} and the remaining parts are not formalized.

\end{document}